\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.1in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor,fancyhdr}
\definecolor{ink}{HTML}{153E56}
\definecolor{accent}{HTML}{006568}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent]{hyperref}
\hypersetup{pdftitle={Minimum moves and rare low-cost heaps in heapsort},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\Prb}{\mathbb P}
\title{\bfseries\color{ink}Minimum moves and rare low-cost heaps\\in heapsort}
\author{Christopher D. Long}
\date{December 8, 2026}
\begin{document}
\maketitle
\begin{abstract}
How little work can heapsort do after the heap has been built?
Count one move for each edge from the root to the final position of the
displaced key in a deletion. We show that the minimum total on $n$ distinct
keys is $\tfrac12 n\lg n+\tfrac12 n\lg\lg n+O(n\lg\lg\lg n)$, with binary
logarithms. The lower bound has only linear error. This determines the
second term for both the best comparison count of ordinary heapsort and
the worst comparison count of bottom-up heapsort with linear upward search.
For a uniformly random heap, the probability of at most
$(1-\varepsilon)n\lg n$ moves is
$2^{-2\varepsilon n\lg n+O_\varepsilon(n\lg\lg n)}$ for each fixed
$0<\varepsilon<1/2$. We obtain the factor two by counting restrictions
on the locations of deep moves forced by nearby shallow moves.
\end{abstract}

\section{Two questions about sortdown}
Consider a complete binary max-heap on the ranks $1,\ldots,n$, stored
in positions $1,\ldots,n$ in level order from left to right. In each
deletion remove the root, take the last key out of the shrinking array
and sift it from the root until it fits. At each descent the larger
child moves up, with the only child used if there is just one.
We count that promotion as one move. The exchange with the last
position and the final placement of the held key are free. In particular
a sift ending at the root costs zero.

Write $M(H)$ for the sum of these final depths over the $n-1$ deletions,
and $\mu(n)$ for its minimum. Write $\lg$ for $\log_2$. Our first result
locates the correction to the leading term.

\begin{theorem}\label{th:min}
There are absolute constants $c,C>0$ such that, for all sufficiently large
$n$, writing $A(n)=\tfrac n2(\lg n+\lg\lg n)$, we have
\[
 A(n)-cn\ \le\ \mu(n)\ \le\ A(n)+Cn\lg\lg\lg n .
\]
\end{theorem}

Our second question asks how many heaps save a fixed fraction of
the leading cost. Give every heap on these ranks the same probability.

\begin{theorem}\label{th:tail}
For fixed $0<\varepsilon<1/2$ and a uniform heap $H$,
\[
 \lg\Prb\{M(H)\le (1-\varepsilon)n\lg n\}
   =-2\varepsilon n\lg n+O_\varepsilon(n\lg\lg n).
\]
\end{theorem}

\subsection{Previous work and the two mechanisms}
Ding and Weiss~\cite{DW} gave best-case comparison lower bounds for
several heapsort variants. Schaffer and Sedgewick~\cite[Sections 3--4]{SS}
reversed deletions to construct inexpensive heaps. Their Theorems 1
and 2 give the leading factor $1/2$, with a linear loss below and
an $O(n\lg\lg n)$ error in the construction for perfect trees.
Bollob\'as, Fenner and Frieze~\cite[Theorem 1]{BFF} obtained bounds
on the same scale for perfect trees and explained the reversal between
best and worst cases for two repair rules. Fleischer~\cite{F} established
the leading worst-case factor $3/2$ for bottom-up heapsort.
Section~\ref{sec:compare} gives the signed second terms.

The lower bound here combines two counts at different depths.
Counting large keys that end in internal positions, as in
\cite[Lemma 4.1]{S} and \cite[Section 2]{BFF}, forces about half the sifts to cross most levels.
Near the root a stronger constraint holds. During a short interval of
reverse growth the keys introduced in that interval are too large to be
sent to new leaves. The supply of older keys near the root then forces
almost all sifts to cross the first $\lg\lg n$ levels, in aggregate.
For the other direction we adapt the alternating groups of
\cite[Section 4]{SS}. Many groups share the cost of bringing large
keys down a common path. A rank bound on the minimum in a shallow set
then permits about half the sifts to end near depth $\lg\lg n$.

The proof of Theorem 3 in \cite[pp.~96--97]{SS} bounds the number of
heaps using fewer than $m$ moves by $(\lg n)^n2^m$ via endpoint depths.
At the threshold in Theorem~\ref{th:tail} this gives a log-probability
upper bound of $-\varepsilon n\lg n+O(n\lg\lg n)$.
Schaffer~\cite[Lemma 3.3 and Theorem 3.1]{S} refined the count near
the mean, obtaining $n\lg n+O(n)$ expected moves. His level count
adds one per pull to our depth count.
Vit\'anyi~\cite[Section 3, Theorem 1 and Claim 2]{V} uses reconstructible
paths and incompressibility to obtain the same mean estimate.
We show that short paths also restrict \emph{where other paths end}.
Counting those restrictions at many scales yields the second copy of
the deficit in the exponent. A single inexpensive initial history
with many continuations gives the reverse inequality.

\section{Growing the heap backwards}\label{sec:inverse}
We recall the pulldown correspondence of
Schaffer and Sedgewick~\cite[Section 3]{SS}. From a heap $H$ of size
$j-1$ choose an endpoint $v$ in that heap and put $x=H[v]$ at the new
leaf $j$. Shift each strict ancestor of $v$ one edge down towards $v$
and install the new maximum $j$ at the root. Call this a \emph{pull}.
Its cost is $d(v)=\lfloor\lg v\rfloor$.

\begin{lemma}\label{lem:pull}
The pull is legal exactly when $x\le H[\lfloor j/2\rfloor]$ in the old
heap. Legal endpoint sequences from size one to size $n$ correspond
bijectively to heaps of size $n$, preserving total cost.
\end{lemma}
\begin{proof}
Every changed old position increases in rank. Along the shifted path
the order is preserved, so only the new edge is in question. The stated
test suffices, including equality when the endpoint is the parent itself.
If the test fails, the parent can be neither the endpoint nor its ancestor,
so its key stays put and the new edge fails.

On deletion, each shifted ancestor beats the held key and any off-path
sibling. The key $x$ fits at its old position after the last leaf is
removed. Thus deletion exactly undoes the pull. Conversely a deletion
specifies its endpoint, and reversing the promotions reconstructs the
original heap. Iteration proves both assertions.
\end{proof}

An existing key that moves goes to a strictly larger index. Its depth
may stay the same on transfer to the last leaf, but never decreases.
In particular, a key transferred out of a fixed prefix cannot return.

\section{A lower bound at two ranges of depths}\label{sec:lower}
Put $m=\lfloor n/2\rfloor$, $s=n-m$ and $a=\lfloor\lg m\rfloor\ge2$.
In the $s$ pulls from size $m$ to size $n$, let $T_d$ count endpoints
at depth at least $d$. The cost of this interval is at least
$\sum_{d=1}^a T_d$.

\paragraph{Internal positions.}
Color the $s$ new ranks red. They form an ancestor-closed subtree
at the end, since each ancestor has larger rank. Only positions in
the prefix $1,\ldots,m$ can have children, so at least $(s-1)/2$ red
keys finish there by counting the $s-1$ red edges. Each such key reached
its position from the root one edge at a time. A transfer to an appended
leaf would have taken it beyond the prefix.
At most $2^d-1$ finish above depth $d$, and one pull shifts at most one
key across the edge levels from $d-1$ to $d$. Hence
\begin{equation}\label{eq:deep}
 T_d\ge (s-1)/2-(2^d-1).
\end{equation}

\paragraph{Depletion near the root.}
Split the interval into consecutive blocks of $a$ pulls, shortening the
last as necessary. Every new leaf has its parent in the prefix, at depth
at least $a-1$. Just before any pull, a key born earlier in the same
block and still in the prefix has descended at most $a-2$ edges.
Indeed its birth used one step, and it has never jumped to a new leaf.
Thus the parent predates the block. By Lemma~\ref{lem:pull} the selected
key also predates it. A key selected above depth $d\le a$ occupied one
of the first $2^d-1$ positions at block start. After transfer it cannot
be selected above that depth again. This gives
\begin{equation}\label{eq:shallow}
 T_d\ge s-\lceil s/a\rceil(2^d-1).
\end{equation}

Use \eqref{eq:shallow} through depth $b=\lfloor\lg a\rfloor$ and
\eqref{eq:deep} for the other $a-b$ depths. The geometric losses are
$O((s/a+1)2^b+2^a)=O(s)$, giving
\[
 \sum_{d=1}^a T_d\ge sb+\tfrac{s}{2}(a-b)-O(s)
                   =\tfrac{s}{2}(a+b)-O(s).
\]
Repeat on the prefix of size $m$. At halving number $i$, starting
with $i=0$, the interval length is $n/2^{i+1}+O(1)$ and
$a=\lfloor\lg n\rfloor-i-1$. For $i\le(\lg n)/2-2$ the loss in
$a+b$ from $\lg n+\lg\lg n$ is $O(i+1)$, whose weighted sum is $O(n)$.
The remaining prefix accounts for $O(\sqrt n\lg n)$ of the target.
This proves the lower bound of Theorem~\ref{th:min}.

\section{A construction with many shallow pulls}\label{sec:upper}
We build a complete history up to a perfect size and stop it at the
desired $n$. Each phase adds a row. Within a pair of neighboring
subtrees, the first subtree receives small keys from the second. This
prepares the second to accept keys from near the root. Interchanging
the two roles in the next phase makes the same procedure possible again.

\subsection{Scales and initial arrangement}
For sufficiently large $n$ put
\[
 \begin{gathered}
 h=\lceil\lg(n+1)\rceil,\qquad u=\lceil\lg h\rceil,\qquad
 b=\lceil3\lg(u+1)\rceil+3,\\
 q=2^{h-u-b},\qquad L=2u,\qquad P=2^L.
 \end{gathered}
\]
Start with a perfect heap of size $2^{h-u}-1$. Its $q$ subtrees rooted
at depth $h-u-b$ are called groups, numbered from left to right.
A group initially has $2^b-1$ keys. Partition the groups into aligned
blocks of $P$ consecutive groups. Each block has a common root $L$
edges above its group roots. The block roots lie strictly below the
two children of the global root for large $h$.
Give the positions above all groups the largest ranks, in heap order.
Of the remaining ranks give the upper half to odd groups and the lower
half to even groups, arranging each group as a heap. Lemma~\ref{lem:pull}
supplies a history for this seed.

In phase $p=0,\ldots,u-1$ append a full row in array order. Each group
grows from $t-1$ to $2t-1$ keys, where $t=2^{b+p}$.
Put $t_*=2^{b+u-1}$. Within each of the two subtrees of the global root
use its top $k$ levels as a reservoir, choosing $k$ least such that
\[
 R=2^k-1\ge 8(h+t_*+1).
\]
Thus $R=O(h(u+1)^3)$ and $k=\lg h+O(\lg\lg h)$. The reservoirs lie
strictly above block roots since $k<h-u-b-L$ for large $h$.
While filling one half of a row, a \emph{shallow} pull uses the opposite
reservoir and costs at most $k$. Every other pull of that phase is called
\emph{deep} and has its endpoint inside the block being filled.

\subsection{The invariant and the exceptions}
In even phases pair groups $(1,2),(3,4),\ldots$ and in odd phases
pair $(2,3),(4,5),\ldots$. Write $(U,V)$ for a pair in that order.
Process every pair except those skipped by these rules. Skip both
members of any pair crossing a block boundary, meeting the first
$\lceil h/t\rceil$ groups of a block, or containing a group marked in
the preceding phase. Skip unpaired groups too. To skip a group, fill
each of its $t$ new positions by pulling from its own parent.
These pulls are legal and deep. Mark every skipped group for the next
phase. An additional marking rule for processed pairs is given below.

Set $e=pL$. The required invariant for each processed pair at phase
start is that
\begin{quote}
after omitting the $e$ smallest keys of $U$ and the $e$ largest keys
of $V$, every remaining key of $U$ exceeds every remaining key of $V$.
\end{quote}
The seed gives this for $e=0$. In every phase $t-1-e>L$ by the choice
of $b$. Before a pair is reached, earlier pulls in this phase have
left its two groups untouched. Their paths can meet ancestors of these
groups, and reservoir pulls stop above them.

\subsection{Filling a pair}
Call the $t-1$ indices of a group present at phase start its \emph{original
positions}. This is a fixed set of indices, even as the keys change.
Pulling from one of them removes one key from the set and brings in
the previous key of the group root's parent. That key exceeds every
key then in the group. Repeatedly choosing the minimum over the
original positions therefore removes the starting keys in increasing
order until they are exhausted.

\begin{enumerate}
\item Fill the first $e+1$ new slots of $U$ by pulling the current
minimum over its original positions. This is legal since the destination
parent belongs to those positions.
\item Fill the remaining $t-1-e$ slots of $U$ by pulling successive
minima over the original positions of $V$. These are the $t-1-e$
smallest starting keys of $V$. By the invariant and step 1 every
original position of $U$ now beats all those keys, including at each
destination parent.
\item Fill the first $e+L$ new slots of $V$ by pulling the current
minimum over its original positions. The parent argument of step 1
applies again.
\item Fill the other $t-e-L$ slots of $V$ by pulling the current minimum
of the opposite reservoir.
\end{enumerate}

Only step 4 uses shallow pulls. Its legality and the passage of the
invariant to the next phase are the essential points of the construction.

\subsection{Why the shallow pulls are legal}
Call a rank \emph{fresh} if it exceeds the size at phase start.
Let $z$ be the heap size just before a processed pair, and put
$W=z-2h-4t$. Call a rank qualified for this pair if it is fresh and
at least $W$.

\begin{lemma}\label{lem:block}
The block root is qualified at the start of the pair. After step 3
all original positions of $V$ are qualified.
\end{lemma}
\begin{proof}
At least $h$ deep pulls have already occurred in this block by the
initial skips. Scan backwards within this block by whole units,
a skipped group or a processed pair, until at least $h$ deep pulls
have been included. Each unit has at most $2t$ deep pulls and at
least half its pulls deep. Thus the window contains fewer than $h+2t$
deep pulls and fewer than $2h+4t$ pulls in total.

Each new root in this window is qualified. Every deep pull shifts
the path to the block root down one edge. A shallow pull changes
only the global root on that path, increasing it. After $r$ deep pulls,
at least the first $r$ vertices of the path, or the entire path if
shorter, are qualified by induction. The block root has depth less than
$h$ and its rank cannot subsequently decrease.

In steps 2 and 3 all endpoint paths pass through the block root and
enter $V$. With at most $L$ initial exceptions, every rank brought
into the original positions of $V$ from above is therefore qualified.
Step 2 leaves exactly $e$ of the
starting keys of $V$ in its original positions. Hence at that time
at most $e+L$ positions can fail qualification. All further arrivals
are qualified since $t-1-e>L$. Qualification is a lower threshold on
rank, so the $e+L$ minimum pulls of step 3 remove every failure.
\end{proof}

Every parent used in step 4 is in the original positions of $V$.
At any point of the pair the heap size is at most $z+2t$, so by distinctness
the minimum of any $R$ positions is at most
\[
 z+2t-R+1 < z-2h-4t=W .
\]
Lemma~\ref{lem:pull} now gives legality regardless of the reservoir's
earlier contents.

\subsection{Passing to the next phase}
In the expanded $U$ there are at most $e+1$ fresh keys. Only step 1
can introduce them, since step 2 exports starting keys of $V$.
While filling a half-row the opposite reservoir changes only in step 4.
Each such pull removes its minimum and brings in the previous global
root, which is fresh by the preceding deep pulls. After $R$ reservoir
pulls in this half-row every reservoir key is fresh, and stays so.
Mark $V$ for the next phase if its pair uses any of the first $R$ such
pulls. This adds at most $R$ marks per half-row.

For each unmarked $V$ all original positions and all slots filled in
step 4 now hold fresh keys. At most $e+L$ keys in the expanded $V$
can predate the phase. Neither group changes again this phase.
Every pair processed next time consists of a former $V$ followed by
a former $U$, both unmarked. Omitting the smallest $e+L$ ranks on the
left and the largest $e+L$ on the right leaves only fresh keys on the
left and old keys on the right. This proves the invariant with allowance
$(p+1)L$ and completes the induction.

\subsection{Counting the deep pulls}
The number of groups skipped or marked in a phase for reasons independent
of previous marks is at most
\[
 O\big((q/P)(1+h/t)+R+1\big).
\]
This counts the block boundaries, initial skips and partners, unpaired
ends and reservoir marks. In $r$ subsequent phases a mark can affect
only the $2r+1$ indices within distance $r$. Summing the independent
sources over all phases, then allowing for this spread, gives at most
\[
 O\left(u\left[\frac qP\left(u+\frac h{2^b}\right)+u(R+1)\right]\right)
 =O(q/h)
\]
skipped groups in any phase. Indeed $P\ge h^2$, $2^b\ge u^3$ and
$q$ grows exponentially in $h$ whereas $R$ is polynomially bounded.
Skips cost $O((q/h)\sum_p 2^{b+p})=O(n/h)$ pulls in total.
Each processed pair contributes $t+e+L$ deep pulls in $2t$ steps.
The total excess over half for these pairs is
$O(qLu^2)=O(qu^3)=O(n/h)$, since $2^h\le 2n$ and $2^u\ge h$.

Truncate the legal history at $n$. One cut pair costs at most an
additional $2t_*=O(n/h)$ in the deep count. Thus after the seed at
most $n/2+O(n/h)$ pulls are deep, each costing at most $h$.
The seed itself costs $O(2^{h-u}h)=O(n)$.
Charging $k$ per later pull and an additional $h-k$ per deep one proves
\[
 \mu(n)\le \tfrac n2(h+k)+O(n)
   =\tfrac n2(\lg n+\lg\lg n)+O(n\lg\lg\lg n).
\]
This completes Theorem~\ref{th:min}.
\section{How rare are low-cost heaps?}\label{sec:rare}
Let $H_n$ count the heaps. Splitting the nonroot ranks between the
two subtrees and iterating gives the usual product formula
\cite[Section 2]{SS}, where $T_v$ denotes the subtree at $v$,
\[
 H_n=\frac{n!}{\prod_v |T_v|},\qquad \lg H_n=n\lg n-O(n).
\]
Indeed, if $h_v$ is the height of $T_v$, then $|T_v|<2^{h_v+1}$.
A descendant $r$ edges below $v$ exists exactly when $2^r v\le n$.
Thus $\sum_v h_v=\sum_{r\ge1}\lfloor n/2^r\rfloor<n$, proving the
estimate by Stirling's formula.

\subsection{A restriction on deep endpoints}
In this section reset $h=\lceil\lg n\rceil$ and $a=\lceil\lg h\rceil+4$.
Write $w_j$ for the endpoint of pull $j$, $d_j$ for its depth, and
\[
 D_j=h-d_j,\qquad D=\sum_{j=2}^n D_j=(n-1)h-M.
\]
Specifying an endpoint at depth $d_j$ takes at most $h-D_j$ bits once
the depth is known. We will save nearly $D$ more bits by locating many
deep endpoints close to the parents of leaves added at about the same time.

Fix an integer $4a\le\ell\le h$. Partition $2,\ldots,n$ into consecutive
blocks of length $B=2^{h-\ell}$ with a possibly shorter last block.
Ignore blocks whose first index $J$ is less than $\lceil n/h\rceil+2$,
discarding $O(n/h+B)$ steps. In every retained block the parents
$q_j=\lfloor j/2\rfloor$ exist at block start and are at depth at least
$h-2a$ for large $n$. Indeed $q_j\ge n/(2h)$, and $B<J-1$ implies
$\max q_j<J$ and $\max q_j<2\min q_j$. In particular the distinct
parents are incomparable under ancestry and occupy at most two depths.

For a step $i$ in a retained block let $A_{i,\ell}$ contain all positions
of depths $h-3a$ through $h$ below or equal to the depth-$(h-3a)$
ancestors of the parents in that block. Set $A_{i,\ell}=\varnothing$
in ignored blocks. These sets depend only on $i,\ell,n$. There are at
most $B$ cutoff ancestors, giving
\begin{equation}\label{eq:size}
 |A_{i,\ell}|\le B\,2^{3a+1}=2^{h-\ell+3a+1}.
\end{equation}

\begin{lemma}\label{lem:near}
Uniformly over these scales and histories,
\[
 \#\{i:w_i\in A_{i,\ell}\}\ \ge\
 \#\{j:D_j\ge\ell+a\}
  -O(n/h+B+n/2^a+n/B).
\]
\end{lemma}
\begin{proof}
In one retained block color the ranks born in it red. At each time in
the block the red positions are ancestor-closed. Consider pulls with
$D_j\ge\ell+a$, or $d_j\le\lg B-a$. If the cutoff is negative there
are none. At most $2B/2^a$ such pulls transfer a nonred key. Each
uses a different key already at or above this cutoff at block start,
since the new leaves are strictly deeper and keys never move up.

Let $s$ of the specified pulls transfer a red key. Each corresponding
parent is red at that pull by Lemma~\ref{lem:pull}. The set $P$ of
these parents has at least $s/2$ members. Take the union of paths from
them up to depth $h-3a$, inclusive. This forest has leaves precisely
$P$ by incomparability. It has $O(B/2^a+1)$ roots. Indeed, at either
possible parent depth, moving up to the cutoff divides an interval of
indices of length at most $B$ by a fixed power of two at least $2^a$,
rounding down. A binary forest with $p$ leaves and $r$ roots has at
least $2p-r$ vertices by counting edges. Our forest therefore has at
least $s-O(B/2^a+1)$ vertices.

All these positions existed at block start, and each has become red
by block end. In a pull the red prefix of the endpoint path shifts down,
with a new red root. At most one position already present can turn red
for the first time, even if the appended leaf also becomes red.
Consequently every forest vertex first turned red at a distinct step $i$,
with $w_i$ at or below that vertex. Such an endpoint belongs to
$A_{i,\ell}$. Summing the losses over retained blocks and restoring the
ignored steps proves the lemma.
\end{proof}

\subsection{Counting the histories}
Let $G_i$ be the largest $\ell$ with $w_i\in A_{i,\ell}$, or zero
if none exists. The number of such memberships for $i$ is at most
$G_i$, whether or not the sets are nested. On summing
Lemma~\ref{lem:near} we get
\[
 \sum_i G_i\ge D-O(na).
\]
Indeed each $D_j$ loses at most $5a$ through the shift and the omitted
scales. Both $\sum_\ell B$ and $\sum_\ell n/B$ are $O(n)$ by geometric
summation, while $h/2^a\le1$. The two savings overlap little.
$G_i>0$ implies $D_i\le3a$ by the depth cutoff. Thus
\[
 \sum_i\min(D_i,G_i)\le 3a(n-1),\qquad
 \sum_i\max(D_i,G_i)\ge 2D-O(na).
\]

Record every $D_i,G_i$ using $O(na)$ bits in total, since both are at
most $h$. For fixed records the endpoint has at most $2^{h-D_i}$
choices and, if $G_i>0$, also at most $2^{h-G_i+3a+1}$ by
\eqref{eq:size}. Multiplying the smaller bounds and allowing for all
records shows that the number of histories with $D\ge d$ is at most
\[
 2^{(n-1)h-2d+O(na)}.
\]
The product is an upper bound even when the steps are dependent.
Substitute $d=(n-1)h-(1-\varepsilon)n\lg n$ and divide by $H_n$.
This proves the upper bound in Theorem~\ref{th:tail}.

\subsection{Many continuations from one short history}
Fix $\varepsilon$ as in the theorem and put
\[
 t=\left\lceil 2\varepsilon n+K n\frac{\lg\lg n}{\lg n}\right\rceil
\]
with $K$ a sufficiently large absolute constant. Eventually $t<n$.
By Theorem~\ref{th:min} there is a history to size $t$ for which
\emph{every} continuation to $n$ has total cost at most
\[
 \tfrac12 t\lg t+O(t\lg\lg t)+(n-t)\lg n
 \le (1-\varepsilon)n\lg n.
\]
Here $\lg t\le\lg n$ and the extra part of $t$ absorbs the error.

Start at $r=t$ and grow in stages from $r$ to $\min(2r,n)$, resetting
$r$ to the new size each time. For a stage of $s$ pulls all destination
parents exist at its start. A parent currently holding rank $x$ permits
exactly $x$ choices by Lemma~\ref{lem:pull}, and its rank never decreases.
Except for at most two single occurrences at the ends, parents occur
twice. Hence at least $k=\max(0,\lfloor s/2\rfloor-1)$ parents occur
twice. Their distinct positive ranks at stage start have product at
least $k!$. These starting ranks bound the branching factors from below
at both occurrences along every continuation. The stage therefore
admits at least $(k!)^2$ continuations, with log count at least
$s\lg s-O(s+1)$.

There are $O_\varepsilon(1)$ stages. Since $s\lg(n/s)=O(n)$, we obtain
at least $(n-t)\lg n-O_\varepsilon(n)$ for the logarithm of the number
of histories. Each yields a different heap. Dividing by at most $n!$
gives log probability at least $-t\lg n-O_\varepsilon(n)$.
Substitution of $t$ finishes Theorem~\ref{th:tail}.

\section{Comparison counts and remaining questions}\label{sec:compare}
Let $C_T$ count key comparisons for ordinary early-stopping repair
with the order convention reversed from \cite{Williams}, and $C_F$ for bottom-up repair with a linear search
back up the path \cite{Wegener}. Both refer first to sortdown alone.

\begin{corollary}
Over heaps of size $n$,
\[
 \begin{aligned}
 \min C_T &= n\lg n+n\lg\lg n+O(n\lg\lg\lg n),\\
 \max C_F &= \tfrac32 n\lg n-\tfrac12 n\lg\lg n+O(n\lg\lg\lg n).
 \end{aligned}
\]
The same estimates hold for the entire sorts with standard Floyd
construction.
\end{corollary}
\begin{proof}
For a deletion leaving $j$ keys, let $D'$ be the depth reached by
following larger children to a leaf, and $d$ the final depth of the
held key. The path keys decrease strictly. Searching upward from the
leaf therefore gives the same insertion position and the same resulting
heap as stopping on descent. There is at most one single-child node.
Ordinary repair costs $2d+O(1)$ comparisons, including a possible
failed test. Full descent costs $D'+O(1)$ child comparisons, followed
by $D'-d+O(1)$ insertion comparisons. Since $D'=\lg j+O(1)$,
\[
 C_T=2M+O(n),\qquad C_F=2n\lg n-M+O(n)
\]
uniformly in the heap. Take extrema and use Theorem~\ref{th:min}.
Floyd's construction~\cite{Floyd} leaves a heap input unchanged
and costs $O(n)$ comparisons by the height sum in
Section~\ref{sec:rare}. Thus every initial heap is attainable within
the same error.
\end{proof}

Can the upper error in Theorem~\ref{th:min} be reduced to $O(n)$?
The reservoir depth in Section~\ref{sec:upper} incurs the extra iterated
logarithm. For the lower tail, the fixed-fraction estimate leaves open
the transition to deviations on the linear scale and the size of
central fluctuations.

\paragraph{AI assistance.}
OpenAI Codex generated the proof arguments, manuscript text and
computational checks, and assisted with literature searches and internal
AI reviews. The contributor reports no human verification of the
mathematical contribution.

\end{document}